\documentclass[12pt,letterpaper,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,textwidth=6.5in,textheight=9in,centering,headheight=12pt,headsep=13pt]{geometry}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,microtype,booktabs,array,url}
\usepackage[unicode,hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\input{glyphtounicode}\pdfgentounicode=1
\hypersetup{pdftitle={The Strong and Super-Strong Forms of Rudin’s Conjecture},
 pdfauthor={Adam Henriksson},
 pdfsubject={Squares in arithmetic progressions},
 pdfkeywords={Rudin's conjecture, arithmetic progressions, squares, Lean 4}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}

\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cl}[1]{\left\lceil #1\right\rceil}
\newcommand{\id}[1]{\texttt{\detokenize{#1}}}
\newcommand{\github}[3]{\href{https://github.com/#1/#2}{#3}}
\newcommand{\rudinfile}[2]{\github{ad-he-nx/strong-super-strong-rudin-lean}{blob/4137d59996089609c9ca5d5a8fefc28098d5166f/#1}{#2}}
\newcommand{\smith}[2]{\github{evnsnclr/rudin-strong-palomar}{blob/77dfc92971b0f27c2cb73943a06252f36877703b/#1}{#2}}
\newcommand{\krav}[2]{\github{alexlegeartis/RudinConjecture}{blob/b9c7abe0cf099a56d608d5e65d6387a52e834277/strong/notes/#1}{#2}}
\newcommand{\beal}[2]{\github{openai/math}{blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/#1}{#2}}
\newcommand{\paperlib}[2]{\github{google-deepmind/formal-papers}{blob/6fbdced1be1cb1154052f19f5ca64052e32dc819/PaperLib/NumberTheory/Diophantine/#1}{#2}}
\newcommand{\pivotfile}[1]{\smith{Pivot/#1.lean}{\id{#1}}}
\newtheorem{mainresult}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\allowdisplaybreaks[1]
\title[The Strong and Super-Strong Forms of Rudin's Conjecture]{The Strong and Super-Strong\\ Forms of Rudin's Conjecture}
\author[The Strong and Super-Strong Forms of Rudin's Conjecture]{Adam Henriksson}
\makeatletter
\let\originalsettitle\@settitle
\def\@settitle{\global\topskip=30pt\relax\originalsettitle}
\def\@setauthors{%
  \begin{center}\medskip\normalfont\small\authors\end{center}}
\makeatother
\date{17 December 2026, revised 18 and 20 December 2026}
\thanks{The span bound replaces the conditional height argument of the earlier preprint~\cite{main}.}
\begin{document}
\begin{abstract}
Let \(M(N)\) be the largest number of squares in \(N\) consecutive terms of a nonconstant arithmetic progression of integers. For \(N\ge6\) we show that \(1+24j\), \(0\le j<N\), attains \(M(N)\). If \(N\ge8\) and \(24N-23\) is a square, every progression attaining \(M(N)\) is obtained from \(1+24j\) by multiplying by a positive square and possibly reversing the order. Both results follow from a sharp lower bound for the span of \(m\) square terms and its equality case. This preprint has not undergone peer review. The Lean~4 proof uses 444 native evaluations that rely on the compiler and runtime. The formal statements of both theorems have passed Tau Ceti's automated Lean checks (Section~\ref{sourcescope}).
\end{abstract}
\maketitle
\vspace{-14pt}
\section{Introduction}\label{intro}
The first eight terms of \(1+24j\) are
\[
           1,\quad 25,\quad 49,\quad 73,\quad 97,\quad 121,\quad 145,\quad 169.
\]
Five of them are squares. If we start one term earlier, at \(-23\), we lose the square \(169\) and are left with four. Among the first nine terms each progression has five squares. At which lengths is the maximizing progression unique up to reversal and multiplication by a positive square?

For integers \(N\ge0\), \(q>0\) and \(a\), put
\[
  Q(N;q,a)=\#\{j\in\Z:0\le j<N,\ a+qj=x^2\text{ for some }x\in\Z\},\quad
  K(N)=Q(N;24,1).
\]
We count zero as a square. Reversing the progression allows us to take \(q>0\), so that \(M(N)=\max_{q,a}Q(N;q,a)\). Rudin's conjecture \cite[\S4.6]{rudin} is that \(M(N)=O(\sqrt N)\). The strong form asks whether \(M(N)=K(N)\) for \(N\ge6\). As Evan Sinclair Smith \cite{issue} observed, his result and that of Alexey Kravatskiy together give the strong form.

For a positive integer \(x\), \(x^2\equiv1\pmod{24}\) if and only if \(\gcd(x,6)=1\). Numbering the terms of \(1+24j\) from zero, the \(m\)-th square therefore has index
\[
 H_m=\begin{cases}
    m(3m-2)/8 & m\text{ even},\\
    (m-1)(3m-1)/8 & m\text{ odd},
 \end{cases}
 \qquad m\ge1.
\]
The first few of these generalized pentagonal numbers are \(0,1,2,5,7,12,15\). We call \(N\) a \emph{jump} if \(N=H_m+1\), or equivalently if \(24N-23\) is a square. González-Jiménez and Xarles \cite{gx} formulated the super-strong conjecture on uniqueness at jumps. They proved both forms through length 52. We retain the common square factor in the second statement.

\begin{mainresult}[Strong Rudin]\label{A}
For every \(N\ge6\), \(M(N)=K(N)\).
\end{mainresult}
\begin{mainresult}[Super-strong Rudin]\label{B}
Let \(N\ge8\) be a jump. Then
\[
 Q(N;q,a)=K(N)\quad\Longleftrightarrow\quad
      (q,a)=(24b^2,b^2)\quad\text{for some }b\in\Z_{>0}.
\]
\end{mainresult}
In particular, at such a jump the only maximizing pair with squarefree \(\gcd(a,q)\) is \((24,1)\).

\section{The span of a set of squares}\label{span}
Call \(j\) a \emph{hit} if \(a+qj\) is a square. By the span of a set of hits we mean the difference between its largest and smallest indices. We may leave out hits between the two extremes. For example, a lower bound of \(H_6=12\) on the span of six hits rules out six squares in twelve terms. In thirteen terms it forces the first and last terms to be squares if there are six hits. This is where the equality case enters.

\begin{lemma}\label{spanlemma}
Let \(m\ge5\). Any \(m\) hits have span at least \(H_m\). If the span is \(H_m\), the common difference and the value at the first selected hit are \(24b^2\) and \(b^2\), respectively, for some positive integer \(b\).
\end{lemma}

\begin{proof}[Proof of Theorems \ref{A} and \ref{B} from Lemma~\ref{spanlemma}]
For \(N\ge6\) put \(m=K(N)+1\). Then \(m\ge5\) and the next square in \(1+24j\) has index \(H_m\ge N\). Any \(m\) hits in \(N\) terms would have span at most \(N-1<H_m\). This proves Theorem~\ref{A}.

At \(N=H_m+1\ge8\) a progression attaining the maximum has \(m\ge5\) hits. By the lemma they include indices 0 and \(H_m\), and the assertion about equality gives \(q=24b^2,\ a=b^2\). Conversely, multiplication by a positive square preserves exactly the square terms.
\end{proof}

\subsection{Reduction to a primitive progression}\label{primitive}
Translate the first selected hit to zero and denote the value there by \(a\). Divide \(a\) and \(q\) by the largest square dividing \(\gcd(a,q)\). This preserves the hits since \(d^2\mid x^2\) implies \(d\mid x\). Write the resulting start and step as \(gA,gQ_0\), with \(g\) squarefree and \(\gcd(A,Q_0)=1\).

At a hit, \(g(A+Q_0j)=x^2\), so \(g\mid x\) and \(g\mid A+Q_0j\). Taking \(j=0\) gives \(g\mid A\). Thus \(\gcd(g,Q_0)=1\) and every hit has index \(j=gt\). On dividing the terms in this residue class by \(g^2\) we obtain \(A/g+Q_0t\), a \emph{primitive} progression, i.e. one with relatively prime start and step. If the original span is \(H\), the new span is \(H/g\). A lower bound \(H_m\) for the latter gives \(H\ge gH_m\). If \(H=H_m\), then \(g=1\). Only the common square factor removed at the outset remains to be restored.

For step 1 the shortest span is \((m-1)^2>H_m\). In a primitive progression a hit of value zero requires step 1. For primitive step 24 the first square is coprime to 6 and hence congruent to 1 modulo 24. If its index in \(1+24j\) is \(H_{r+1}\), the span is at least \(H_{r+m}-H_{r+1}\). Increasing \(r\) by two increases this difference by at least \((3(m-1)-1)/2\). At \(r=1\) the excess over \(H_m\) is \(H_{m+1}-H_m-1>0\). Hence equality is possible only for \(r=0\), giving first value 1.

Write \(n=m-1\) for the number of gaps. It remains to rule out
\begin{equation}\label{rival}
 \begin{gathered}
  a>0,\quad q>1,\quad q\ne24,\quad \gcd(a,q)=1,\\
  0=v_0<\cdots<v_n\le H_m,\qquad a+qv_i=x_i^2\quad(0\le i\le n)
 \end{gathered}
\end{equation}
for every \(n\ge4\). The indices \(v_i\) and roots \(x_i\) are integers, with \(x_i>0\). We call such a progression together with its selected indices a \emph{rival}. Conversely, a rival would have at least \(m\) squares in \(H_m+1\) terms, contradicting Theorem~\ref{A} if it has more than \(m\), and Theorem~\ref{B} otherwise.

\subsection{The comparison for the maximum}\label{previous}
Kravatskiy \cite{krav} proved the comparison in Theorem~\ref{A} for \(0<|q|\le10^{3135}\) using a finite computation. Smith \cite{smith} proved it in Lean for \(q>10^{3135}\) with positive coprime parameters. To see why the ranges suffice \cite{issue}, suppose that \(K(N)+1\) hits can be selected in \(N\ge6\) terms. Section~\ref{primitive} preserves these hits in a primitive progression of at most \(N\) terms. Step 1 is impossible by the span bound for ordinary squares. Otherwise the new start is positive, and on extending the progression to \(N\) terms we contradict one of the two comparisons. Smith's Lean proof of the reduction leaves the bounded-step comparison as a hypothesis.

This argument does not rule out a tie. Kravatskiy \cite{eventual} obtained uniqueness at sufficiently large jumps assuming Theorem~B of OpenAI's \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-abc-conjecture-December-11-2026/build/main.tex}{\emph{The \(abc\) conjecture}}. To prove uniqueness at every jump \(N\ge8\), we must allow \(v_n=H_m\) in \eqref{rival}. This gives \(H_m+1\) positions to search. The effect of this extra position can already be seen at \(m=20\) in the proof of Lemma~\ref{initial}.

\section{The first twenty-one squares}\label{short}
\subsection{Parity}
Suppose a rival exists. Choose one with as few hits as possible, and assume for the moment that \(m\ge13\). For \(q\) odd the indices of odd squares lie in one residue class modulo 8, and those of even squares in one residue class modulo 4. Set \(u=\cl{m/2}\), \(w=\fl{m/2}+1\). As \(u+w=m+1\), there are at least \(u\) odd roots or at least \(w\) even roots. In the corresponding subprogression their span is at most \(H_m/8\) or \(H_m/4\). Both alternatives contradict the assertion for fewer hits, since
\begin{equation}\label{parity}
                   H_m<8H_u,\qquad H_m<4H_w.
\end{equation}
In fact \(8H_k\ge3k^2-4k+1\). For \(k=u\) the right-hand side exceeds \(3m^2/8\). For odd \(m\), \(4H_w\ge(3m^2-2m-1)/8>H_m\), and for even \(m\), \(w=m/2+1\) gives \(4H_w\ge(3m^2+4m)/8\).

For \(q\) even all the roots are odd by primitivity. Hence \(8\mid qv_i\). Put \(d=8/\gcd(8,q)\), replace \(q\) by \(dq\) and divide the indices by \(d\). As \(a\) is odd, the new progression is still primitive. If \(dq=24\) and \(d>1\), its span is too short for step 24 by Section~\ref{primitive}. We are thus left with \(8\mid q,\ q\ne24\). These reductions are due to Kravatskiy \cite{krav} and Smith \cite{smith}. The strict inequalities in \eqref{parity} allow the last index of the original progression to equal \(H_m\).

\subsection{A bound for a block of hits}\label{tangent}
We shall use the same estimate for a short progression and for a block of hits within a longer one. Put
\[
  c_0=0.011595,\qquad
  T(s)=2.020+\tfrac{17}3\log2+\tfrac54\log3+4.04638\log s
\]
with natural logarithms. For \(8\mid q\), a block of \(k\ge5\) hits in a primitive progression with positive start and span at most \((k-4)s\), \(s>0\), gives
\[
                       c_0\log q\le T(s).
\]
Indeed, for gaps \(d_1,\ldots,d_4\) between five successive selected hits, Smith's tangent estimate \cite{smith} has the form
\[
             s c_0\log q\le sT(s)+\sum_{\nu=1}^4\lambda_\nu(d_\nu-s)
\]
with fixed nonnegative coefficients \(\lambda_\nu\). Sum over the \(k-4\) groups of five. For each fixed \(\nu\), the gaps in position \(\nu\) are distinct gaps of the block. Their sum is at most \((k-4)s\), so the total contribution of the correction terms is nonpositive. Translating the beginning of a block to zero replaces \(a\) by \(a+qv_j\), which is still prime to \(q\).

\begin{lemma}\label{initial}
There is no rival with \(5\le m\le21\).
\end{lemma}

\begin{proof}
For \(5\le m\le12\) the assertion follows at once from González-Jiménez and Xarles \cite[Theorem~1]{gx} at \(N=H_m+1\), since \(8\le N\le52\). The Lean proof checks these cases directly. In view of the parity argument, a least rival with \(m\ge13\) may be taken to have \(8\mid q\). For \(5\le m\le28\) one has \(H_m\le12(m-4)\), and for \(8\mid q\) Section~\ref{tangent} gives \(c_0\log q\le T(12)<660c_0\log10\). Thus \(q<10^{660}\) in the short searches with \(8\mid q\). For odd steps the initial cases also use the square classes modulo 16 and 32. The descent used for the Fermat--Euler theorem on four squares in arithmetic progression is adapted from PaperLib \cite{paperlib}.

\smallskip\noindent\textit{Selection of eleven hits.}
For \(14\le m\le21\) put \(f_i=v_i-11i\) and let \(j\) be the last index where \(f_i\) is largest and \(k\) the first where it is smallest. Following Smith \cite{smith}, we shall select eleven hits in one of the two directions. We have \(f_0=0\), and \(f_n\le-65\) unless \(m=20\). For \(m=20\), \(H_{20}=145\), so that the bound is \(f_{19}\le145-11\cdot19=-64\).

For \(1\le t\le9\) and \(i+t\le n\),
\[
 f_i-f_{i+t}=11t-(v_{i+t}-v_i)\le63.
\]
For \(t\le3\) this follows by strict increase. For \(4\le t\le9\) a sublist of \(t+1\) hits has span at least \(H_{t+1}+1\) by the earlier cases, since it is in the same primitive progression with step different from 24. As \(f_j-f_n\) and \(f_0-f_k\) are at least 64, we have \(j+10\le n\) and \(k\ge10\).

If \(f_j-f_{10}\ge33\), take eleven successive hits starting at \(j\). If \(f_{10}-f_k\ge33\), take eleven going backwards from \(k\). Measure the distances \(s_i\) from the first hit in the chosen direction. In either case
\[
          s_i<11i\quad(1\le i\le10),\qquad s_i+33\le11i\quad\text{for some }i.
\]
For example, in the first case \(s_i-11i=f_{j+i}-f_j<0\) by the choice of the last maximum, and we take \(i=10-j\) for the second inequality.

If both tests fail, \(f_j-f_k\le64\). This forces \(n=19,\ f_j=0,\ f_k=-64\) and \(f_{10}=-32\). Since \(j\le9\) and \(k\ge10\), repeat the two tests with 9 in place of 10. If both fail again, \(f_9=-32\). Taking \(s_i=v_i\) for \(0\le i\le10\) gives
\[
                   s_i\le11i,\qquad s_9=67,\qquad s_{10}=78 .
\]
This is the extra case at twenty hits.

\smallskip\noindent\textit{The finite checks.}
We adapt Smith's short search \cite{smith} to the inclusive interval \(0,\ldots,H_m\) and check the extra case at \(m=20\) separately. If some lists survive, we can delete a position \(z\) and run the search again. If no list survives this time, every admissible list must contain \(z\). When five positions in a span of seven are each forced in this way, they must occur together, contradicting the case \(m=5\). The results of the short checks are combined in \rudinfile{Rudin/SpanAssembly.lean}{\id{Rudin/SpanAssembly.lean}}, in the theorem \id{Rudin.Span.initial21}.
\end{proof}

\subsection{A direct check for small steps}\label{smallsteps}
For \(13\le m\le21,\ 8\mid q,\ q\le20\,000,\ q\ne24\) we can also check the result directly. For each invertible square residue modulo \(q\), list its positive roots up to \(q\) in increasing order and extend the list periodically by adding multiples of \(q\). A shortest span uses consecutive roots and starts in the first period, since replacing \(x<y\) by \(x+q,y+q\) increases \(y^2-x^2\).

Count \(x\) as the first root and let \(y\) be the \(m\)-th. The \(850\,856\) lists give \(10\,134\,772\) choices of \(x\) and \(91\,212\,948\) comparisons. In all of them \(y^2-x^2>qH_m\). The least value of \((y^2-x^2)/q-H_m\) is 12. It is attained, for example, at \(q=120,\ x=1,\ m=13\), where \(y=91\) and the span is \(69=H_{13}+12\).

\section{Bounds on the step and its prime divisors}\label{bounds}
By Lemma~\ref{initial}, a rival with the least number of hits has \(m\ge22\). We may take \(8\mid q\). Throughout the estimates we use
\[
                        8v_i\le8H_m<3m^2.
\]
Thus the same upper bound for the positions is available whether the last index equals \(H_m\) or is smaller.

\subsection{Five squares}
Smith \cite{smith} applies the cyclic inequality from OpenAI's Lean development for Beal's conjecture \cite{beal} to Kravatskiy's signed pivots \cite{krav}. For five hits of span \(D\) the resulting estimate is
\begin{equation}\label{five}
       c_0\log q\le 7.725\log D+8+\max\{9,\log(7D)\}.
\end{equation}
For \(m\ge2000\) divide the \(m-1\) gaps into \(\fl{(m-1)/4}\) disjoint groups of four, leaving at most three gaps over. One of the groups has sum \(D\le2m\), since their sums add to at most \(H_m<3m^2/8\) and there are at least \((m-4)/4\) groups. Put \(z=(m-2000)/2048\). Then \(D\le4096(1+z)\). By \(\log(1+z)\le z\) and \(\log2<0.694\), the right hand side of \eqref{five} is at most \(82.75+8.725z\). On the other hand the sign estimate in \cite{main}, proved in \rudinfile{Rudin/Large.lean}{\id{Rudin/Large.lean}}, gives
\[
                         \log q\ge7(m-314)+1984.
\]
After multiplication by \(c_0\) this exceeds 159 at \(m=2000\) and increases faster than the upper bound.

For \(22\le m\le1999\) put \(Y=3m^2/8\) and \(T_0=Y/(m-5)\). Smith's averaged inequality and its numerical bounds \cite{smith} give
\begin{align}
 c_0\log q&\le4\log T_0+0.35\log9+2.020+7\log2+\frac{\log Y}{m-5},\notag\\
 \log q&<2195+2\max\{m-220,0\}.\label{mean}
\end{align}
For \(220\le m\le1999\), Smith \cite{smith} also shows that \(0.96m\log m<\log(q/4)\). With this inequality and \(v_0=0\), the determinant estimate of Kravatskiy \cite{krav} in Smith's form \cite{smith} gives a set \(S\) of \(m-15\) distinct odd primes with
\[
 \log q\ge\frac{m-1}{m}
 \left(2\sum_{p\in S}\log p-\frac m9\log m-10\log Y\right)
 \ge2195+2(m-220),
\]
contrary to \eqref{mean}. The last inequality uses the first \(m-15\) odd primes in place of \(S\). For \(22\le m\le219\), Smith shows that \(q\) has at least 18 distinct prime divisors. Since \(8\mid q\), each still divides \(q/4\). Writing \(p_i\) for the \(i\)-th prime and using \eqref{mean} for the upper bound gives \(4\cdot10^{23}<4\prod_{i=1}^{18}p_i\le q<2^{3200}\).

\subsection{The number of prime divisors}\label{prime}
Write \(R=q/4,\ s=\omega(R)=\omega(q)\), where \(\omega\) counts distinct primes. For \(p\mid R\) put \(P_p=p^{v_p(R)}\) and \(w_p=\log P_p\). Here \(v_p(R)\) denotes the exponent of \(p\) in \(R\). For \(22\le m\le219\) we shall use
\begin{equation}\label{support}
               s\ge m-4,\qquad m\ge25\ \Longrightarrow\ s\ge m-3 .
\end{equation}
The first bound is due to Kravatskiy \cite[\S3]{primeobstruction}. Smith's centered inequality \cite{smith} gives
\[
 m\left((m-1)\sum_{p\mid R}w_p^2-\log^2R\right)
 \le (m-1)^2\log^2(3m^2/4).
\]
For any \(s-4\) of the primes let \(W\) be the sum of their weights. If the other four have sum \(V\), then \(\sum w_p^2\ge W^2/(s-4)+V^2/4\). Using \(\log R=W+V\) and completing the square in \(V\) gives
\[
        m(m-1-s)W^2\le(m-1)(s-4)(m-5)\log^2(3m^2/4).
\]
Suppose \(m\ge s+5\), so \(18\le s\le214\). Put
\[
 B_{18}=\prod_{\substack{11\le p\le61\\p\ {\rm prime}}}p,\qquad
 B_{s+1}=B_s\max\{67,3(s+1)-5\}.
\]
We can take \(W\ge\log B_s\). At \(s=18\) discard the four smallest primes. For the step from \(s\) to \(s+1\), set aside the largest prime and apply induction to the other \(s\). The prime set aside is at least 67 and at least \(3(s+1)-5\), since primes greater than 3 lie in only two residue classes modulo 6. Adding its weight gives the required bound.

For \(x=s+5\) and \(x=219\) we check the inequality
\[
           (s-4)(x-5)\log^2(3x^2/4)<(x-1-s)\log^2 B_s .
\]
Take the largest integer \(a\) with \(2^a\le B_s^8\) and the least integer \(b\) with \(\cl{3x^2/4}^{32}\le2^b\). In each case \((s-4)(x-5)b^2<(x-1-s)(4a)^2\). The left-hand side of the logarithmic inequality is convex in \(x\) on this interval, and the right-hand side is affine. The inequality therefore holds at \(x=m\), contradicting the centered bound.

For the second assertion of \eqref{support} it remains to exclude \(s=m-4\ge21\). Apply Cauchy--Schwarz separately to the eleven smallest prime divisors of \(R\) and the remaining prime divisors. If \(V\) is the sum of the weights on the complement, the same centered estimate gives
\[
             3mV^2\le(m-1)(s-11)(m-12)\log^2(3m^2/4).
\]
For \(L\le s\le U\) use the row of Table~\ref{supporttable} with these endpoints. There are exactly \(L-11\) primes in \([37,B)\), and \(2^f\le(\prod_{37\le p<B}p)^8,\ 2^g\le B^8\), the product being over primes. The \(i\)-th prime in the complement is at least the \((11+i)\)-th prime, so
\[
                  8V\ge(f+(s-L)g)\log2 .
\]
Taking \(b\) as above at \(x=m\), the integer comparisons for \(21\le s\le215\) are
\[
             (m-1)(s-11)(m-12)b^2<3m\bigl[4(f+(s-L)g)\bigr]^2 .
\]
Multiplying by \((\log 2/32)^2\) gives the required contradiction.

\begin{table}[htbp]
\caption{Lower bounds for the product after omitting eleven primes.}\label{supporttable}
\centering\small
\begin{tabular}{@{}rrrrr@{\hspace{3em}}rrrrr@{}}
\toprule
\(L\)&\(U\)&\(B\)&\(f\)&\(g\)&\(L\)&\(U\)&\(B\)&\(f\)&\(g\)\\
\midrule
21&29&79&459&50&76&113&389&3840&68\\
30&46&127&935&55&114&169&631&6567&74\\
47&75&223&1937&62&170&215&1019&10895&79\\
\bottomrule
\end{tabular}
\end{table}

\section{A determinant with weights on the prime powers}\label{weighted}
For large \(m\) it was enough to count prime divisors. Near \(m=190\) we also need a bound on the number of small prime powers in the determinant. We use Kravatskiy's weighted signs \cite{krav}, with the row selection and divisibility argument of Smith \cite{smith}. We first give the calculation for \(176\le m\le199\).

\subsection{Choice of rows}\label{rows}
Keep \(R,P_p,w_p,Y\) as in Section~\ref{bounds} and put \(X=x_{m-1}\), \(Z=2\log X-2\log Y\). For each \(p\mid R\) choose signs \(\sigma_{pi}\) such that
\[
                       x_i\equiv\sigma_{pi}x_0\pmod{P_p}.
\]
Indeed \(q\mid(x_i-x_0)(x_i+x_0)\), and an odd \(p\mid q\) cannot divide both factors. At 2 the roots are odd and one of the factors is \(2\bmod4\). We therefore choose the sign at 2 so that the congruence holds even modulo \(2P_2\).

Form a nonsingular \(m\times m\) matrix \(A\) from the rows below, maximizing the sum of their scores.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Row&Score\\
\midrule
\((x_i v_i^j)_i,\ 0\le j<9\)&\(8192\)\\
The constant row \(\mathbf 1\) and the sign row at 2&\(4096\)\\
The sign row \(\sigma_p\) at an odd prime&\(\min(4096,P_p)\)\\
Coordinate vectors&\(0\)\\
\bottomrule
\end{tabular}
\end{center}
The coordinate vectors give one nonsingular choice. In a maximizing matrix any replacement of a row by one of higher score makes the determinant zero. Thus the cofactor vector of each row is orthogonal to all rows of higher score. Denote by \(S\) the odd primes whose rows occur in \(A\), and by \(a_0\) the number of coordinate rows.

\subsection{Divisibility and the upper bound}\label{det}
For \(p\in S\) expand
\[
             \frac{x_i}{x_0}\left(1+\frac{qv_i}{x_0^2}\right)^{-1/2}
                        \pmod {P_p^9}
\]
through degree eight in \(v_i\). The denominators are prime to \(p\), since \(p\nmid x_0\) and the binomial coefficients in this expansion have powers of 2 as denominators. As \(P_p\mid q\), all omitted terms vanish modulo \(P_p^9\). The truncated expression has square 1 modulo \(P_p^9\) and equals \(\sigma_{pi}\) modulo \(p\). Since \(p\) is odd, it equals \(\sigma_{pi}\) modulo \(P_p^9\). Its scalar product with the cofactor vector of \(\sigma_p\) vanishes modulo \(P_p^9\), since all nine rows \((x_iv_i^j)_i\) have higher score. Hence \(P_p^9\mid\det A\).

We shall see below that \(a_0\le1\). This gives \(|S|\ge m-12\) and at least \(m-10\) rows of signs, counting the constant row. Subtracting one such row from all the others shows that \(2^e\mid\det A\), where we can take \(e=165\) for \(m\le189\) and \(e=179\) for \(m\ge190\). Consequently
\[
  2e\log2+18\sum_{p\in S}w_p
   \le 2\log|\det A|
   \le m\log m+18\log X+72\log Y-118\log2 .
\]
For the upper bound suppose first that all nine rows \((x_iv_i^j)_i\) occur. In place of \(v_i^j\) use the monic polynomials \(f_j(v_i)\) given by
\[
 \begin{gathered}
 f_0=1,\quad f_1(t)=t-Y/2,\quad f_{2r}=f_r^2-Y^{2r}/2^{4r-1}\quad(r=1,2,4),\\
 f_3=f_2f_1,\qquad f_5=f_4f_1,\qquad f_6=f_4f_2,\qquad f_7=f_4f_3 .
 \end{gathered}
\]
This triangular change leaves the determinant unchanged. On \(0\le t\le Y\) we have
\[
 |f_j(t)|\le 2^{-g_j}Y^j,\qquad
 (g_0,\ldots,g_8)=(0,1,3,4,7,8,10,11,15).
\]
Since \(\sum g_j=59\), Hadamard's inequality gives the bound. If any of these nine rows is absent, apply Hadamard's inequality directly to the monomials. The missing row saves a factor of at least \(X\), and \(X\ge2^{59}\) by \eqref{support} and \(X^2\ge R\).

Using \(\log m<5.30,\ \log Y<9.61\) and Smith's endpoint inequality \cite{smith}, we obtain
\begin{equation}\label{endpoint}
  2\sum_{p\in S} w_p-\frac{5.30m}{9}-96.1+\frac{2(e+59)}9\log2
                  \le Z,\qquad \frac{m-1}{m}Z\le\log q .
\end{equation}
Before proving \(a_0\le1\) we can still use \eqref{endpoint} with the term \(2(e+59)\log2/9\) omitted. This follows by using the monomials and ignoring the power of 2 dividing the determinant.

For the endpoint inequality put \(L_*=(X-x_0)^2/q,\ U_*=4X^2/q\). For \(i<j\) factor \(R=R_+R_-\), putting \(P_p\) in \(R_+\) if the two signs agree and in \(R_-\) if they differ. By the choice of signs, including the congruence modulo \(2P_2\), we have \(R_+\mid(x_j-x_i)/2\) and \(R_-\mid(x_j+x_i)/2\). Hence \(R_+/R_-=R_+^2/R\le L_*\) and \(R_-/R_+\le U_*\), so
\[
 -\log U_*\le\sum_{p\mid R}w_p\sigma_{pi}\sigma_{pj}=\log(R_+/R_-)\le\log L_* .
\]
The diagonal terms are all \(\log R\). Summing over the \(m^2\) ordered pairs gives
\[
  0\le\sum_{p\mid R} w_p\Bigl(\sum_i\sigma_{pi}\Bigr)^2\le m\log R+m(m-1)\log L_* .
\]
Since \(X(X-x_0)\le qv_{m-1}\le qY\), we have \(Z\le\log q-\log L_*\). This proves the second inequality in \eqref{endpoint}.

\subsection{Counting the small prime powers}\label{profilepart}
For an integer \(0\le B<4096\) let
\[
 S_B=\{p\in S:P_p\le B\},\qquad C_B=\{p:p\text{ is an odd prime},\ p\mid R,\ P_p\le B\}.
\]
For every \(u\ge0\) we have
\begin{equation}\label{profile}
 |S_B|(2u\log R-u^2)\le m^2(10.31)^2+2um\sum_{p\in C_B}w_p .
\end{equation}
To see this, project orthogonally onto the span of the cofactor vectors of the rows of \(A\) with score at most \(B\). As the cofactor vectors are independent, the projection \(\Pi\) has rank \(r=|S_B|+a_0\). Its range is orthogonal to \(\mathbf 1\) and to every sign row outside \(C_B\).

Write the signs as columns. Centering the preceding interval as in \cite{smith}, take \(z=\tfrac12\log(U_*/L_*)\ge0\). Since \(L_*U_*=(v_{m-1}+L_*)^2\le(2Y)^2\), the off-diagonal entries below have absolute value at most \(\log(2Y)<10.31\), and the diagonal vanishes. Thus
\[
 E=\sum_{p\mid R}w_p\,\sigma_p\sigma_p^{\mathsf T}
              +z\mathbf 1\mathbf 1^{\mathsf T}-(\log R+z)I,\qquad
 \|E\|_F^2\le m^2(10.31)^2 .
\]
Since \(\|\sigma_p\|^2=m\), we have
\(\operatorname{tr}(\Pi E)\le m\sum_{p\in C_B}w_p-r(\log R+z)\).
Expanding \(0\le\|E+u\Pi\|_F^2\) proves \eqref{profile} with \(r\) on the left. For \(2u\log R-u^2\ge0\) we can replace \(r\) by \(|S_B|\). Otherwise the inequality is immediate.

For \(B=0\) the rank is \(a_0\). Taking \(u=\log R\) gives \(a_0(\log R)^2\le m^2(10.31)^2\). We apply this twice. First use \eqref{support} to bound \(R\) below by the product of the first \(m-3\) primes. This gives the first bound on \(\log R\) in each row below. Next bound \(a_0\) as above and use \(|S|\ge m-11-a_0\).
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(m\)&\(\log R\ge\)&\(a_0\le\)&\(|S|\ge\)&Improved \(\log R\ge\)&\(\log R\ge\) for \(a_0\le1\)\\
\midrule
176--189&790&6&159&1550&1660\\
190--199&880&5&174&1760&1860\\
\bottomrule
\end{tabular}
\end{center}
To obtain the last two columns, use the estimate
\[
       \sum_{p\in S} w_p\ge\sum_{p\in S}\log p\ge1222-(205-j)7.16
       \qquad (159\le j\le\min\{|S|,205\}).
\]
Indeed, the sum of the logarithms of the first 205 odd primes is at least 1222 and none exceeds \(7.16\). With \(j\) as in the fourth column the preliminary form of \eqref{endpoint} gives the fifth column, after subtracting \(\log4\). These improved bounds force \(a_0\le1\) in both ranges. Thus \(|S|\ge m-12\), and the full inequality \eqref{endpoint} with \(j=164\) and \(178\), respectively, gives the last column.

\subsection{Summing over the cutoffs}\label{sum}
Suppose that \(m\le H,\ \log R\ge W,\ |S|\ge j\). Let \(2^\beta\) be an upper bound for a common multiple of the positive odd integers up to \(B\). Since the \(P_p\) for \(p\in C_B\) are pairwise coprime, their product divides this common multiple. For nonnegative integers \(u,t\) with \(u^2\le2uW\), \eqref{profile} gives \(|S_B|\le t\) whenever
\[
 106296100H^2+1386296uH\beta+10^6(t+1)u^2
                  <2\cdot10^6(t+1)uW .
\]
We have rounded \(2\log2\) upwards to \(1.386296\). Put \(\eta=(\log2)/100\) and choose \(z_B\) with \(2^{z_B}\le(B+1)^{100}\). At most \(t\) of the selected prime powers are at most \(B\), so at least \(j-t\) weights reach \(z_B\eta\). For increasing cutoffs \(B_i\) write \(t_i,z_i\) for the corresponding bounds. Summing the increments of \(\sum_{p\in S}\min(w_p,z_i\eta)\) gives
\begin{equation}\label{sumbound}
       \sum_{p\in S}w_p\ \ge\ \eta\sum_i(j-t_i)(z_i-z_{i-1}),
              \qquad z_0=0,\quad z_i\ge z_{i-1},\quad t_i\le j .
\end{equation}
For example, take \(H=181,\ W=1660,\ j=164\). The first two choices of \((B,u,t,z_B,\beta)\) are \((2,1571,1,158,1)\) and \((10,1196,2,345,9)\). Their combined contribution to the integer sum is \(163\cdot158+162\cdot187\).

Table~\ref{iterations} gives the bounds obtained by repeating this calculation, keeping the matrix fixed. In each row \(H\) is the upper endpoint of the range. Each value of \(W\) gives the corresponding lower bound \(G\) for the integer sum in \eqref{sumbound}. Use \(0.00693147G\) as a lower bound for \(\sum_{p\in S}w_p\) in \eqref{endpoint}. Subtracting \(\log4\) gives a new lower bound on \(\log R\). For the next calculation we may take any \(W\) no larger than this bound.
\begin{table}[htbp]
\caption{Successive bounds on \(\log R\) and the resulting bound on \(\log q\).}\label{iterations}
\centering\small
\begin{tabular}{@{}rrlll@{}}
\toprule
\(m\)&\(j\)&\(W\)&\(G\)&\(\log q\ge\)\\
\midrule
176--181&164&1660&145092&1800\\
182--185&170&1660, 1903&150753, 154615&1955\\
186--187&174&1660, 1957&154642, 159527&2020\\
188--189&176&1660, 1982, 2055&156453, 161740, 162818&2069\\
\midrule
190&178&1860, 2057, 2100&161723, 164827, 166848/165763&2128\\
191--193&179&1860, 2064, 2108&162334, 165587, 167384/166299&2134\\
194--199&182&1860, 2090&164643, 169296/168216&2145\\
\bottomrule
\end{tabular}
\end{table}

For the last three rows we already know \(\log q\ge2050\) before the final calculation. We claim that \(|S|\ge m-11\) or \(\log q\ge Z+6\). In fact if \(8L_*\le Y\), then \(\sqrt{L_*U_*}\le9Y/8\), so \(10.31\) in the centered bound can be replaced by \(9.86\). Since \(\log R\ge2048>199\cdot9.86\), this leaves no coordinate row. If \(8L_*>Y\), then \(U_*\le32Y\), giving \(\log q\ge Z+\log Y-3\log2>Z+6\). In each entry of the form \(G_1/G_2\), the first value uses \(j+1\). The second uses \(j\) and the stronger bound \(\log q\ge Z+6\). For example, at \(m=190\) the two bounds on \(\log q\) exceed 2130 and 2132, respectively.

The 19 sums in the table use 64 distinct cutoffs and \(1\,144\) integer comparisons. They can also be checked without the lists of cutoffs in the Lean files. For \(B=2,4,\ldots,1800\) take the least \(\beta\) with \(\operatorname{lcm}(1,3,\ldots,B-1)\le2^\beta\) and the largest \(z_B\) with \(2^{z_B}\le(B+1)^{100}\). Use
\[
 t_B=\min_{u=10,20,\ldots,\,10\fl{W/10}}
     \fl{\frac{106296100H^2+1386296uH\beta}{10^6u(2W-u)}} .
\]
Summing \(\max(0,j-t_B)(z_B-z_{B-2})\) with \(z_0=0\) gives 19 sums exceeding the corresponding \(G\)'s by at least 393.

\subsection{Excluding 190 or more hits}\label{high}
Apply Section~\ref{tangent} with \(s=Y/(m-4)\). Since \(s\) increases with \(m\) here, it suffices to check \(m=190,193,199\), the upper endpoints of the last three rows. The corresponding upper bounds on \(s\) are \(72.783,73.907,76.156\). Thus \(\log q\) is strictly below \(2128,2134,2145\) on these rows, contradicting Table~\ref{iterations}.

We give the corresponding bounds for \(200\le m\le219\). Here \(\log(2Y)<10.5,\ \log m<5.4,\ \log Y<9.81\). By \eqref{support} the first 197 primes give \(\log R>1150\). Hence \(a_0\le4\) and \(|S|\ge185\). Using the ordinary prime sum as before gives
\[
  \log R\ge\tfrac{199}{200}\bigl(2(1222-20\cdot7.16)-219\cdot5.4/9-98.1\bigr)-\log4>1900.
\]
Thus \(a_0\le1\) and \(|S|\ge m-12\) throughout.

For \(200\le m\le209\) four cutoffs suffice. Put \(C=|S_{79}|+|S_{159}|+|S_{319}|+|S_{639}|\). The same projection argument, now with the bound \(10.5\) in place of \(10.31\), gives \(C\le146\) for \(\log R\ge2000\) and \(C\le136\) for \(\log R\ge2120\). The individual bounds are \(11,20,40,75\) and \(10,19,37,70\), respectively. To see how this improves the prime sum, add \(\log2\) to \(\log p\) for each of the four cutoffs at least \(p\). The adjusted value cannot decrease on replacing an odd prime \(p\) by \(P_p\). Indeed for \(p\ge17\) an extra factor \(p\) covers all four additions, and for \(p=3,5,7,11,13\) this follows by checking the powers through the first one above 639. The first 205 odd primes have 236 additions in all and their adjusted values are at most \(\log1278\), a lower bound for each later prime. Thus for \(j\le\min\{|S|,205\}\) the determinant comparison gives
\[
 Z\ge2\bigl(1222-(205-j)7.16+(236-C)\log2\bigr)
             -\frac{5.36\cdot209}{9}-97.3+\frac{496}{9}\log2.
\]
Here \(\log m<5.36,\ \log Y<9.73\), and we use \(e=189\). The same inequality with \(j=188\) and the term \((236-C)\log2\) omitted, using just the ordinary primes, gives \(\log R\ge2000\). Using \(C\le146\) then gives \(\log q\ge2130\), hence \(C\le136\). As above we can take \(j=m-11\) or use \(j=m-12\) with \(Z+6\le\log q\). We get \(\log q\ge2150\) at \(m=200\) and \(\log q\ge2164\) for \(201\le m\le209\).

For \(210\le m\le211\) we can use the ordinary prime sum. We have \(|S|\ge198\) and \(\log Y<9.73\), and can take \(e=199\). With \(m\le211\) the determinant bound becomes
\[
  Z\ge2(1222-7\cdot7.16)-\frac{5.36\cdot211}{9}-97.3+
       \frac{516}{9}\log2\ge2160.
\]
Thus \(\log q\ge(209/210)\cdot2160>2149\). The same two cases as before give either \(|S|\ge199\), allowing us to replace 7 by 6 in the display, or \(\log q\ge Z+6\). Both give \(\log q\ge2164\).

For \(212\le m\le219\), use \(e=199\) and
\[
                \sum_{p\in S}\log p\ge1222-5\cdot7.16+(m-212)6.93 .
\]
Even without the polynomial improvement to Hadamard's inequality we obtain
\[
 \log q\ge\frac{m-1}{m}
 \left(2\sum_{p\in S}\log p-\frac{5.4m}{9}-98.1+\frac{398}{9}\log2\right)
 \ge2166+2(m-212).
\]
In each case \(T(Y/(m-4))/c_0\) is strictly smaller than the stated lower bound. This excludes the remaining values through 219. Section~\ref{bounds} has dealt with \(m\ge220\).

\section{Selecting twenty-one squares}\label{select}
Suppose a rival exists and choose one with the least number \(m\) of hits. By Sections~\ref{short}--\ref{weighted} we have \(22\le m\le189\) and may take \(8\mid q\). We shall select twenty-one hits and bound the distance of each from the first.

First, \(3\mid q\). Otherwise the indices of squares congruent to 1 modulo 3 lie in one class modulo 3. The other squares are divisible by 9, so their indices lie in one class modulo 9. Put \(u=\cl{3m/5},\ w=m+1-u\). The first class contains at least \(u\) hits or the second at least \(w\). Since \(3H_u>H_m\) and \(9H_w>H_m\), either case contradicts minimality. The inequalities follow from \(8H_k\ge3k^2-4k+1,\ u\ge3m/5,\ w>2m/5\).

Let \(D_0=\prod_{3\le p\le61,\ p\ {\rm prime}}p\), the product of the first seventeen odd primes. By \eqref{support} and the bound of Section~\ref{tangent},
\begin{equation}\label{cap}
  24\mid q,\qquad 8D_0=469\,153\,525\,437\,627\,883\,933\,080\le q<2^{3089}.
\end{equation}
Indeed, \(H_m\le75.65(m-4)\) for \(22\le m\le199\), and \(T(75.65)<3089c_0\log2\).

For \(176\le m\le189\) let \(F(m)\) be the lower bound on \(\log q\) from Table~\ref{iterations} and let \(\rho\) be as in Table~\ref{gaps}. We have \(T(\rho)<c_0F(m)\) in each of the four cases. For \(\rho=28,44,52,61\) we may use the upper bounds \(3.333,3.785,3.952,4.111\) for the corresponding logarithms. We conclude that
\begin{equation}\label{spacing}
                   v_{j+t}-v_j>(t-3)\rho\qquad (t\ge4,\ j+t\le n).
\end{equation}
Otherwise Section~\ref{tangent} applied to these \(t+1\) hits gives \(c_0\log q\le T(\rho)\).

Kravatskiy \cite[\S6]{rank} and Smith \cite{smith} select the first twenty-one positions of a translated block by maximizing \(v_j-90j\). With \eqref{spacing} we can reduce 90 to 73. Choose the \emph{last} index \(j\) maximizing \(v_j-73j\). Since \(v_0=0\) we have \(v_j\ge73j\). If \(t=n-j\le19\), then
\[
           \Delta_m=H_m-73(m-20)\ \ge\ 73(19-t)+(v_n-v_j).
\]
Table~\ref{gaps} compares the two sides. The maximum of \(\Delta_m\) is attained at one of the endpoints for each parity, by convexity.
\begin{table}[htbp]
\caption{Bounds if fewer than twenty hits follow \(v_j\).}\label{gaps}
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(m\)&\(F(m)\)&\(\rho\)&Largest \(\Delta_m\)&Lower bound on the right\\
\midrule
22--175 & -- & -- & 82 & \(H_{20}=145\)\\
176--181 &1800&28&442&\(16\cdot28=448\)\\
182--185 &1955&44&697&\(16\cdot44=704\)\\
186--187 &2020&52&829&\(16\cdot52=832\)\\
188--189 &2069&61&964&\(16\cdot61=976\)\\
\bottomrule
\end{tabular}
\end{table}

For \(t\le3\) the right-hand side is at least \(16\cdot73\). For \(4\le t\le19\) in the first row, Lemma~\ref{initial} and Section~\ref{primitive} give \(v_n-v_j\ge H_{t+1}\). Since successive differences up to \(H_{20}\) are less than 73 we get \(73(19-t)+H_{t+1}\ge H_{20}\). The other rows use \eqref{spacing} and \(73(19-t)+(t-3)\rho\ge16\rho\). In every case the lower bound on the right exceeds the upper bound on the left.

Thus \(j+20\le n\). By the choice of the last maximum, \(v_{j+i}-73(j+i)<v_j-73j\) for each \(1\le i\le20\). Hence
\begin{equation}\label{window}
            s_0=0,\qquad s_i=v_{j+i}-v_j<73i\qquad (1\le i\le20).
\end{equation}
In particular the span of these twenty-one hits is at most \(1459\).

\section{The finite search}\label{search}
It remains to show that the twenty-one positions in \eqref{window} cannot all be hits of a rival satisfying \eqref{cap}. González-Jiménez and Xarles \cite{gx} ruled out sets of positions by finding four that cannot all be occupied by squares. In Kravatskiy's test \cite{rank} the four positions may themselves admit squares. What matters is whether they can occur among twenty-one hits in the same short interval.

\subsection{The elliptic curve}\label{curve}
Take four of the indices \(v_j,\ldots,v_{j+20}\) in the selected block. In increasing or decreasing order they can be written as \(z+\varepsilon hi\), where
\[
  i\in\{0,b,c,d\},\qquad 0<b<c<d,\quad \gcd(b,c,d)=1,\quad
  h>0,\quad\varepsilon\in\{1,-1\}.
\]
Here \(z\) is the first of the four indices in the chosen order and \(h\) is the greatest common divisor of the three differences from \(z\). We call \((0,b,c,d)\) the shape and \(h\) its dilation. Put
\[
 A=a+qz,\qquad \tau=\varepsilon hq/A,\qquad u=b(d-c),\quad v=c(d-b).
\]
Since \(0<u<v\), we have the elliptic curve
\[
       E:\quad y^2=x(x+u)(x+v),\qquad T=(bc,bcd).
\]
There is a rational point \(P\) with \(x(P)=bc+bcd\tau\). Indeed, at this abscissa the three factors are
\[
              bc(1+d\tau),\qquad bd(1+c\tau),\qquad cd(1+b\tau).
\]
Each factor in parentheses is the ratio of a square term to \(A\), itself a positive square. Thus the product is a square and the factors have the same square classes as at \(T\). By complete 2-descent \cite[Chap.~X]{silverman} we have \(P-T\in2E(\Q)\). The coordinate \(X=x+v\) used in the verification gives
\[
              y^2=X(X-v)(X-(v-u)),\qquad X(T)=cd .
\]
The difference of two abscissae is unchanged by this translation.

For a shape to be used in an exclusion we check that \(E(\Q)\) has rank one, that its torsion is killed by 2 and that \(T\) generates the group modulo torsion. Local conditions on square classes bound the rank. To see why the list of classes is finite, consider a prime \(p\nmid 2uv(v-u)\). Deal separately with the point at infinity and the three points with \(y=0\). At any other point, if \(x\) has negative \(p\)-adic valuation then all three factors have that valuation, which must be even. If \(x\) is \(p\)-integral, at most one factor can have positive valuation and that valuation is again even. It therefore suffices to consider the sign and the primes dividing \(2uv(v-u)\).

To check that \(T\) generates modulo torsion we must in particular rule out \(T=[\ell]R'\) for an odd prime \(\ell\). Kravatskiy \cite{rank} reduces this question to a finite list of possible points \(R'\). In the split coordinates the program writes \(X(T)=d_0g^2\), with \(d_0\) squarefree. It tests possible abscissae \(d_0i^2\) by requiring
\[
                (d_0i^2-e)(X(T)-e)\ \text{to be a square}
                \qquad(e=v,\ v-u).
\]
The residue tests discard only candidates that fail a necessary condition. We test the remaining candidates exactly.

Write \(P=T+2R'\) with \(R'\in E(\Q)\). By the group conditions we have \(R'=[r]T+S\) with \(2S=0\), so \(P=[2r+1]T\). Since \(\tau\ne0\), \(x(P)\ne x(T)\). Thus \(P=\pm[k]T\) for an odd integer \(k\ge3\).

\subsection{How many multiples to test}\label{multiples}
By \eqref{cap} we have \(\log q<2142\) and \((\log q)/n<103\). Since \(v_n\le H_m\le H_{189}<33\,825\), the sign estimate of \cite[\S3.2]{main} gives \(\log(a+qj)<2274\) for \(0\le j\le v_n\). The diameter \(d\) is at most \(1459\), so the height estimate for the split coordinates, valid for \(d\le2048\), gives \(\widehat h(P)<2290\), in the normalization of \id{Point.lean}. We use the quadraticity of the canonical height \cite[Chap.~VIII]{silverman}.

After three duplications of \(T\), the bit-length estimate in the height calculation gives an integer \(L\) satisfying \(0.69L\le3\cdot4^3\widehat h(T)\). The test requires \(L>0\) and uses
\[
           M_0=\fl{\sqrt{\frac{300\cdot2290\cdot4^3-1}{69L}}}.
\]
Since \(\widehat h(P)=k^2\widehat h(T)\), we obtain
\[
       69k^2 L\le 300\cdot4^3\widehat h(P)
                   <300\cdot2290\cdot4^3\le69(M_0+1)^2L .
\]
It follows that \(k\le M_0\). This bound is the same for every dilation of a given shape.

\subsection{Recovering the step}\label{residues}
For each odd \(k\) from 3 to \(M_0\) and each dilation \(h\) under consideration write
\[
           \frac{U}{V}=\frac{x([k]T)-bc}{hbcd}
\]
in lowest terms, with \(V>0\). At an actual occurrence this equals \(\varepsilon q/A\). Since \(\gcd(A,q)=1\), we have \(q=|U|\). For an unreduced pair \((U',V')\ne(0,0)\), put \(g=\gcd(U',V')\). The restrictions in \eqref{cap} become
\[
       8D_0g\le |U'|,\qquad 24g\mid |U'|,\qquad |U'|<2^{3089}g .
\]
The program treats \((0,0)\) separately. It passes the preliminary test and cannot by itself justify an exclusion.

For a hit at \(z+\varepsilon w\), dividing its value by \(A\) gives
\begin{equation}\label{filter}
              1+wU/V\in\{r^2:r\in\Q\},\qquad
              V(V+wU)\text{ is an integer square}.
\end{equation}
Indeed, multiplication by \(V^2\) gives the second assertion, since an integer that is a rational square is an integer square. Cancelling \(g\) divides the integer being tested by \(g^2\), so no genuine hit is lost.

Although the span in \eqref{window} is at most 1459, the calculation allows \(-1640\le w\le1640\). Represent \(w\) by bit \(i=1640-w\). The integer in \eqref{filter} is \(V(V+1640U)-iUV\). For each modulus the program keeps the bits for which this integer is a square residue. If their intersection has at most twenty elements, the multiple is impossible, since every one of the twenty-one hits would give a different bit. For an exclusion, every odd multiple in the stated range must either fail the step test or leave at most twenty offsets.

The calculation of the abscissae uses the identity
\[
    x(P_1+P_2)x(P_1-P_2)
     =\left(\frac{x(P_1)x(P_2)-uv}{x(P_1)-x(P_2)}\right)^2
\]
where defined, in the original coordinates of Section~\ref{curve}. The program uses integer pairs and treats exceptional denominators separately. The same abscissa can be used for all the dilations.

\subsection{The table of excluded positions}\label{entries}
For a given list of dilations we may test either \((0,b,c,d)\) or its reflection \((0,d-c,d-b,d)\). A successful test in one orientation excludes both. For each accepted dilation we enter the two rows
\[
  (hb,hc)\longmapsto hd,\qquad
  \bigl(h(d-c),h(d-b)\bigr)\longmapsto hd .
\]
A row \((r,s)\mapsto t\) means that if \(z,z+r,z+s\) are present, \(z+t\) is forbidden. We need only enough rows to exclude every possible block of hits in \eqref{window}. A quartet for which no exclusion has been proved remains available.
\begin{table}[htbp]
\caption{Shapes used to construct the table of exclusions.}\label{shapes}
\centering\small
\begin{tabular}{@{}lr@{}}
\toprule
Shapes&Number\\
\midrule
Primitive proposals & \(7\,192\,384\)\\
Selected and certified & \(7\,169\,051\)\\
Unselected & \(23\,333\)\\
Selected quartets with dilations, before reflection & \(9\,720\,196\)\\
\bottomrule
\end{tabular}
\end{table}

The selection is recorded by one bit per proposed shape. Table~\ref{shapes} gives the counts. One proposed exclusion, \((0,32,65,825)\) at dilation one, failed its arithmetic check. For this reason bit 9121 of batch \id{B0301}, counting from zero, is set to 0. The corrected batch and the search were checked again with this quartet left available.

\subsection{Completeness of the search}\label{traversal}
The first two positive positions \(b=s_1,\ c=s_2\) satisfy \(1\le b\le72,\ b<c\le145\). Hence there are
\[
                     \sum_{b=1}^{72}(145-b)=7\,812
\]
initial pairs. For each pair start with \(0,b,c\) and remove the fourth positions forbidden by this triple. Whenever a position is appended to the prefix, remove the fourth positions forbidden by all newly formed triples. The difference \(d\) is stored in bit \(1640-d\), so translation of a row by \(z\ge0\) is a right shift by \(z\) bits.

Suppose that a prefix has a genuine completion. All the remaining positions in the completion are initially available and none can be deleted by a verified row. If the prefix has length \(\ell\) and the available positions are \(y_1<y_2<\cdots\), the \(r\)-th further position in any completion is at least \(y_r\). We can therefore discard the prefix if there are too few positions left or if
\[
                  y_r\ge73(\ell+r-1)\quad\text{for some }1\le r\le21-\ell .
\]
Otherwise we try both omitting the least available position and including it. A genuine completion survives in one of these branches. By induction, a prefix with a completion can never pass the exclusion test. The test returns false both on reaching twenty-one positions and on exhausting its allowance of \(1641\) recursive steps.

\begin{samepage}
The test succeeds on all \(7\,812\) initial pairs, as described in Section~\ref{verification}. Hence no rival satisfying \eqref{cap} can have a block of hits as in \eqref{window}. Since Section~\ref{select} produces such a block from any rival with the least number of hits, this proves Lemma~\ref{spanlemma}. Theorems~\ref{A} and \ref{B} follow as in Section~\ref{span}.\hfill\(\square\)\par
\end{samepage}

A separate count of the prefixes is given in Table~\ref{prefixes}. The length counts the initial position 0. A call which only skips a position does not count as a new prefix. Leaving \((0,32,65,825)\) available adds 28 prefixes at length eight and five at length nine. Of the \(156\,905\,681\) prefixes just two reach length sixteen and none reach length seventeen.
\begin{table}[htbp]
\caption{Number of prefixes in a separate traversal of the final table.}\label{prefixes}
\centering\small
\begin{tabular}{@{}rr@{\hspace{2.8em}}rr@{\hspace{2.8em}}rr@{}}
\toprule
Length&Prefixes&Length&Prefixes&Length&Prefixes\\
\midrule
3&\(7\,812\)&8&\(14\,671\,767\)&13&\(6\,792\)\\
4&\(643\,290\)&9&\(17\,410\,952\)&14&\(300\)\\
5&\(19\,188\,434\)&10&\(8\,885\,560\)&15&\(10\)\\
6&\(84\,509\,817\)&11&\(1\,635\,466\)&16&\(2\)\\
7&\(9\,810\,412\)&12&\(135\,067\)&17--21&\(0\)\\
\bottomrule
\end{tabular}
\end{table}

\section{Consequences and two further reductions}\label{consequences}
\subsection{The maximum at every length}
\begin{corollary}\label{first}
For \(m\ge5\) there is a progression of \(N\) terms containing at least \(m\) squares if and only if \(N\ge H_m+1\). For \(N\ge6\) let \(r=\fl{\sqrt{24N-23}}\). Then
\[
           M(N)=\fl{\frac{r+1}{6}}+\fl{\frac{r+5}{6}} .
\]
For \(N=0,1,\ldots,5\) the maxima are \(0,1,2,3,3,4\).
\end{corollary}
\begin{proof}
The first assertion follows from Lemma~\ref{spanlemma} and the progression \(1+24j\). For the second, count the positive integers up to \(r\) in the two residue classes \(1,5\bmod6\) and apply Theorem~\ref{A}. For the shorter lengths we use the fact that four distinct squares cannot form an arithmetic progression \cite{paperlib}. The example \(49+120j\) in \cite{gx} has squares at indices \(0,1,2,4\), so its initial segments attain all six maxima.
\end{proof}
For instance \(M(10^{12})=1\,632\,993\). For \(N\ge7\), applying Theorem~\ref{A} at both lengths gives \(M(N)>M(N-1)\) precisely at the jumps.

\subsection{Uniqueness}
Among increasing progressions with squarefree \(\gcd(a,q)\) the maximizer is unique precisely at jumps \(N\ge8\). Indeed, at such jumps Theorem~\ref{B} gives only \((24,1)\). At a nonjump \(N\ge8\) take the progression starting at \(-23\) in the introduction. Its count is \(K(N-1)=K(N)\). Through length seven, \((120,49)\) attains each maximum, as does \((24,1)\) except at length five. For \(N=5\) a second primitive pair is
\[
              (q,a)=(4\,269\,720,418\,609).
\]
The positive square roots at indices \(0,2,3,4\) are \(647,2993,3637,4183\), respectively. For decreasing progressions we reverse the order. The parameters at a jump \(N\ge8\) are then \(q=-24b^2,\ a=b^2-q(N-1)\).

\subsection{Sharp constants}
For every nonconstant progression we have
\[
     5Q(N;q,a)^2\le16N\quad(N\ge0),\qquad
     8Q(N;q,a)^2\le25N\quad(N\ge6).
\]
For \(m=M(N)\ge5\) use Corollary~\ref{first} and the identity
\[
  8\bigl(25(H_m+1)-8m^2\bigr)
  =\begin{cases}
     11m^2-50m+200 & m\text{ even},\\
     (m-5)(11m-45) & m\text{ odd}.
   \end{cases}
\]
This proves the second inequality for \(m\ge5\), and hence the first since \(25/8<16/5\). For \(m\le4\) use the small maxima in Corollary~\ref{first}. At positive lengths equality in the first bound occurs only for four hits at \(N=5\), and in the second only for five hits at \(N=8\).

There is also a uniform estimate \(\lvert3M(N)-\sqrt{24N}\rvert<2\). For \(N\ge6\) put \(m=M(N)\) and use \(H_m+1\le N\le H_{m+1}\) and \(24H_{i+1}+1=(3i+1+(i\bmod2))^2\). These give
\[
                      3m-2<\sqrt{24N}<3m+2 .
\]
The six shorter lengths satisfy the estimate directly. Along odd \(m\) with \(N=H_{m+1}\), the upper gap \(\sqrt{24N}-3m\) tends to 2, so the constant cannot be decreased.

\subsection{Bounds on the original step}\label{original}
Kravatskiy \cite[\S4]{primeobstruction} obtained the upper bound in Theorem~\ref{A} for \(\omega(q)\le17\) or \(q\le(N-1)^{10}\). Without the search in Section~\ref{search} we can prove \(Q(N;q,a)\le K(N)\) for \(N\ge6\) and the equality criterion of Theorem~\ref{B} at jumps \(N\ge8\) whenever the original step \(q>0\) satisfies at least one of the conditions
\[
 \begin{gathered}
  \omega(q)\le17,\qquad q<8D_0,\qquad q\le16(N-1)^{10},\\
  K(N)\ge25\quad\text{and}\quad\omega(q)+3<K(N).
 \end{gathered}
\]
Suppose one of the two conclusions fails. If there are more than \(K(N)\) hits, select \(m=K(N)+1\) of them. If at a jump there are \(K(N)\) hits with \((q,a)\) outside the family \((24b^2,b^2)\), take \(m=K(N)\). In both cases \(N-1\le H_m\), and Section~\ref{primitive} gives a rival. Here \(m\) need not be minimal. The lemma \id{Bands.excludes} in \id{BandFinal.lean} excludes every rival with \(m\ge190\), treating odd steps by residue classes. For this argument we only use the exclusion for \(m\ge220\). Thus we need consider only \(22\le m\le219\).

Let \(q'\) be the primitive step in Section~\ref{primitive}. Then \(q'\mid q\). The normalization for even steps adds no prime. For odd \(q'\) separate the square values into the classes
\[
         1\bmod8,\quad4\bmod32,\quad16\bmod128,\quad64\bmod512,\quad0\bmod256.
\]
For each modulus \(d\) the corresponding indices lie in one residue class, giving a progression of at most \(1+\fl{H_m/d}\) terms. Each block of 155 terms has at most 20 hits since \(H_{21}=155\), by Lemma~\ref{initial} and Section~\ref{primitive}. In a remainder of length \(r\), use \(K(r)\) when \(r\ge6\) and \(r\) otherwise. Summing excludes \(22\le m\le100\) for odd steps. If \(q'\) is even but \(8\nmid q'\), all hit indices are even by Section~\ref{short}. The same count with \(d=2\) rules this out for \(m=22\).

For the remaining odd steps, the descent in Section~\ref{short} gives a shorter rival at step \(8q'\) in the odd-root class, or at step \(q'\) after dividing the even squares by four. Steps 1 and 24 are impossible by strict shortening. Repeating until an even step is reached adds no odd prime, so there were at least seventeen odd prime divisors by Section~\ref{prime}. Thus \(\log q'\ge\log D_0>52\). If \(s=\omega(q')\le17\), the odd centered inequality gives
\[
     m(m-18)52^2\le s(m-1)^2\log^2(3m^2/4)\le17(m-1)^2\,11^2 ,
\]
impossible for \(101\le m\le219\). For odd \(q'\) we may now repeat the proof of \eqref{support} with the odd centered bound. At \(m=22\) we have \(8\mid q'\) and at least seventeen odd prime divisors, so \(q'\ge8D_0>16H_{22}^{10}\). For \(23\le m\le219\), \(q'\ge2D_0\,67^{m-22}\ge8D_0\) and \(2D_0\,67^{m-22}>16H_m^{10}\). Since \(q'\mid q\), the bounds on \(q'\) and \(\omega(q')\) rule out all four conditions above.

\subsection{Two consecutive jumps}\label{twotests}
Set \(C_m=Q(H_m+1;q,b^2)\). Theorems~\ref{A} and \ref{B} together are equivalent to the nonexistence of integers \(m,q,b\) satisfying
\[
 \begin{gathered}
  22\le m\le189,\quad 24\mid q,\quad 8D_0\le q<2^{3089},\quad
  0<4b<q,\quad\gcd(b,q)=1,\\
  \omega(q)\ge m-4,\qquad m\ge25\Rightarrow\omega(q)\ge m-3,\qquad C_m=C_{m+1}=m .
 \end{gathered}
\]
If either theorem fails, choose a rival as in Section~\ref{select} and write \(x_0=b+kq/4\) with \(0\le b<q/4\). Then \(b\) is coprime to \(q\) and positive. The roots \(y_i=x_i-kq/4\) are positive and strictly increasing, and \(y_i^2-b^2=q(v_i-k(x_i-x_0)/2)\). The new indices are integral, increase from zero and do not exceed the old ones.

For this fixed pair \((q,b^2)\) we have \(C_m\ge m\). Choose the largest \(r\ge5\) for which \(C_r\ge r\). Such an \(r\) exists since the bounds of Sections~\ref{bounds} and \ref{weighted} rule out \(r\ge190\). Relabel \(r\) as \(m\), so \(22\le m\le189\). Then \(m\le C_m\le C_{m+1}<m+1\), and \eqref{support} applies to these hits. Conversely any such triple contradicts Theorem~\ref{B}, since \(q\ge8D_0\) and \(\gcd(q,b)=1\). The search of Section~\ref{search} avoids enumerating the possible steps.

\section{Verification of the computations}\label{verification}
In Lean~4.34.1, Theorems~\ref{A} and \ref{B} appear in \id{Rudin/Weighted/Resolved.lean} as \id{theoremA} and \id{theoremB} in the namespace \id{Rudin.Finished}. Both allow every \(q>0\) and \(a\in\Z\). The lemma \id{count_eq} identifies the two definitions of the count. The positions in Lean are numbered from zero, so \id{position_eq} reads \(H_{i+1}=\operatorname{pos}(i)\). The lemma \id{jump_eq} identifies the two definitions of a jump.

\subsection{The estimates}
Table~\ref{sources} lists the principal files in Smith's development \cite{smith} used for the reductions and estimates. Smith adapts Koc's work \cite{koc} on primitive progressions and the passage to the maximum. The definitions for natural numbers come from Formal Conjectures \cite{fc}. The proof that four distinct squares cannot form an arithmetic progression in \rudinfile{Rudin/FourAP.lean}{\id{Rudin/FourAP.lean}} adapts the descent in PaperLib \cite{paperlib}. The statements for the natural-number convention in \id{RudinABC} use the corresponding files of Kravatskiy \cite{krav}.

\begin{table}[htbp]
\caption{Files in the \id{Pivot} directory of \cite{smith}. Each name links to the source.}\label{sources}
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Argument&File names, omitting \id{.lean}\\
\midrule
Reduction&\pivotfile{PivotTransfer}, \pivotfile{WindowClasses}, \pivotfile{WindowParity}, \pivotfile{FoldEven}\\
Selection and search&\pivotfile{WindowPrefix}, \pivotfile{SmallElevenTurn}, \pivotfile{SmallWideDFS}\\
Five squares&\pivotfile{Five}, \pivotfile{MeanBridge}, \pivotfile{MeanTangent}, \pivotfile{MeanWindows}\\
Averaging&\pivotfile{MeanResult}, \pivotfile{WindowAverage}, \pivotfile{MiddleLarge}\\
Prime divisors&\pivotfile{MiddleShort}, \pivotfile{MiddleCenter}, \pivotfile{MiddlePrimorial}, \pivotfile{WindowPrimeList}\\
Determinant&\pivotfile{DetChoice}, \pivotfile{DetDivide}, \pivotfile{DetEndpoint}, \pivotfile{DetFinal}, \pivotfile{WindowDeterminant}\\
\bottomrule
\end{tabular}
\end{table}

The polynomials of Section~\ref{det} are in \id{Rudin/Sharp/Basis.lean}. In \id{Rudin/Weighted}, the files \id{BandTables} and \id{BandSums} give the common multiples and integer comparisons for \eqref{sumbound}. The lists for Table~\ref{iterations} are in \id{DensityCases} and \id{BandQuotes}. The bounds on the step are applied in \id{DensityEven}, \id{BandEven} and \id{Score}. The comparisons for 210 through 219 hits are in \id{Rudin/Sharp} and \id{Rudin/Tighter}. The selection in Section~\ref{select} is proved in \id{DensityGap}. It suffices to test \(s_i<73i\), a smaller family than the one with \(s_i\le90i\) in \id{Rudin.Span.window_only}.

\subsection{The two parts of the finite test}
The initial result \id{Rudin.Span.initial21} covers 4 through 20 gaps. Using this, \id{Rudin.Finished.sufficient} reduces the proof to showing that the Boolean expression \id{CompleteTest.check} evaluates to true. Its definition is
\begin{center}
\id{Plans.all.all Closing.accepted && Board.test Plans.grid 1 72}
\end{center}
The first part checks the arithmetic in Section~\ref{search}. The group and height tests are in \id{PacketFast.lean}. The rank and residue calculations are justified in \id{EngineProof.lean}, \id{ECycleProof.lean} and \id{CacheProof.lean}. The implication from a successful test to an exclusion is \id{Sieve.sound}. The lemmas \id{Closing.trial_sound}, \id{Closing.safe_of_test} and \id{CompleteTest.rows} justify reflection and assembly of the table.

The second part searches all the initial pairs of Section~\ref{traversal}. The induction proving completeness is \id{Board.covers}. By \id{Parallel.test_eq} the parallel evaluation gives the same answer as the sequential test. The result is \id{Plans.searched}.

To see why the two parts use exactly the same data, consider the list \id{Evidence.certified}. It pairs each of the 443 batches with a proof of acceptance. Removing the proofs gives the original data in the original order. This equality, \id{Evidence.same}, is proved by reflexivity. The lemma \id{Evidence.tested} gives the first part of the test. Together with \id{Plans.searched} it proves \id{Rudin.Finished.verified}. Applying \id{sufficient} to \id{verified} gives
\[
  \id{Rudin.Finished.resolution}\ :\
     \id{Strong}\ \land\ \id{SuperStrong}\ \land\ \id{AllScales}.
\]
The lemma \id{span_iff} then recovers the span statement.

\subsection{What the verification uses}\label{trust}
The final theorems have no conjectural mathematical hypothesis. The 444 evaluations by \id{native_decide} rely on the Lean compiler and runtime. The only other axioms reported are \id{propext}, \id{Classical.choice} and \id{Quot.sound}. The file \id{ClosingAudit.lean} checks the proposition for each native assertion. Table~\ref{audit} gives the counts.
\begin{table}[htbp]
\caption{Dependencies of the 54 declarations in the audit.}\label{audit}
\centering\small
\begin{tabular}{@{}lrl@{}}
\toprule
Declarations&Number&Native assertions\\
\midrule
Preliminary, including \id{initial} and \id{sufficient} & 21 & None\\
\id{Evidence.tested}, \id{Evidence.confirmed} & 2 & 443 arithmetic batches\\
\id{Plans.searched} & 1 & One traversal\\
Final, including \id{theoremA} and \id{theoremB} & 30 & All 444\\
\bottomrule
\end{tabular}
\end{table}

The recorded build was incremental, with five search threads. The final audit ran without acceleration. The kernel replay checked \(2\,746\) declarations in 255 modules above \id{Rudin.SpanAssembly} and \id{Rudin.Weighted.Endpoint}. A separate \id{LeanChecker} run covered 18 modules. Both replays accept the native assertions as axioms without evaluating them again.

\subsection{Source code and scope of verification}\label{sourcescope}
The \github{ad-he-nx/strong-super-strong-rudin-lean}{tree/4137d59996089609c9ca5d5a8fefc28098d5166f}{Lean repository}
(commit \id{4137d599}) uses Lean~4.35.0. The six statements appear in
\rudinfile{RudinChallenge.lean}{\id{RudinChallenge.lean}} and their proofs in
\rudinfile{RudinSolution.lean}{\id{RudinSolution.lean}}. The proofs use only
\id{propext}, \id{Classical.choice} and \id{Quot.sound}.

The repository proves Theorem~\ref{A} for \(6\le N\le157\) and \(N\ge17\,877\), and Theorem~\ref{B} at jumps with \(8\le N\le156\) or \(N\ge18\,096\). It also gives the squarefree specialization, bounds on individual steps and a criterion involving two consecutive jumps. The reduction in
\rudinfile{Rudin/SpanTwentyOne.lean}{\id{Rudin.Span.window_only}} uses \(s_i\le90i\) and leaves the finite exclusion as a hypothesis. The following commands build the six proofs and list their axioms.
\begin{verbatim}
git clone https://github.com/ad-he-nx/strong-super-strong-rudin-lean
cd strong-super-strong-rudin-lean
git checkout --detach 4137d59996089609c9ca5d5a8fefc28098d5166f
lake exe cache get
lake build RudinChallenge RudinSolution
python3 scripts/check-axioms.py
\end{verbatim}

Lean's Comparator matched all six statements with their proofs and checked the permitted axioms. The \github{ad-he-nx/strong-super-strong-rudin-lean}{actions/runs/50684406356}{Palomar workflow} provides a separate mechanical check of these six results. Its scope excludes the 444 native evaluations in Section~\ref{trust}.

The \github{TauCetiProject/TauCetiRoadmap}{pull/7621}{Tau Ceti roadmap (pull request \#7621)} describes the unrestricted argument, including the sharper window \(s_i<73i\) for \(i>0\). The \github{TauCetiProject/TauCetiRoadmap}{actions/runs/50684445587/job/156397179584}{automated build} successfully compiled
\github{ad-he-nx/TauCetiRoadmap}{blob/703e075af10de0ccd44620dc0156906e552863ff/TauCetiRoadmap/StrongRudin/Suggested.lean}{\id{Suggested.lean}}, including the statements of Theorems~\ref{A} and~\ref{B} and their deductions from three open proof goals. These goals are the reference count, the reduction to the window and its exclusion.

\para{The full calculation}Replaying the 444 native evaluations in Section~\ref{trust} requires the separate Lean~4.34.1 sources, arithmetic batches and search data. These inputs are absent from the two repositories linked above. The original build used Mathlib~\cite{mathlib}, Lake, \id{leanc}, Python~3.10 or later and a Linux C++17 toolchain. It regenerated 210 arithmetic modules, 37 data files, \id{Proposals.lean} and \id{Evidence.lean}. The counts in Table~\ref{prefixes} can be recomputed in C++ with OpenMP. The Lean proof uses the search in Section~\ref{traversal} directly.

\para{Use of AI tools}AI models assisted with the research, the programs and a draft of this paper. GPT-6.3 Astra made the main AI contributions to the proof. OpenAI Codex (GPT-6) assisted with the Lean~4.35.0 port and the revision of the verification notes.

\end{document}